\documentclass[12pt,a4paper]{article}
\ifdefined\pdftrailerid
  \pdftrailerid{\pdfmdfivesum file{\jobname.tex}}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[hmargin=25mm,top=24mm,bottom=24mm,headheight=21pt,headsep=5.5mm]{geometry}
\usepackage{booktabs,xcolor,titlesec}
\definecolor{ink}{HTML}{142E46}
\definecolor{sea}{HTML}{006761}
\definecolor{slate}{HTML}{465D71}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered,bookmarksopen]{hyperref}
\hypersetup{pdftitle={An isolated minimum and effective dimension bounds for projections of the ternary Cantor product},
pdfauthor={Axel Hu (sponsor)},pdfsubject={Entropy increments, exact overlaps and quantitative dimension estimates},
pdfkeywords={Cantor measure, orthogonal projections, entropy, dimension drop, exact overlaps}}
\titleformat{\section}{\color{ink}\Large\bfseries}{\color{sea}\thesection}{.65em}{}
\titleformat{\subsection}{\color{ink}\large\bfseries}{\color{sea}\thesubsection}{.6em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}[\,]
\titlespacing*{\section}{0pt}{3ex plus .4ex minus .6ex}{1.35ex}
\titlespacing*{\subsection}{0pt}{2.6ex plus .5ex minus .4ex}{1ex}
\titlespacing*{\paragraph}{0pt}{1.8ex plus .3ex minus .2ex}{.5em}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\footnotesize\sffamily
    \color{slate}Projections of the ternary Cantor product\hfil
    \hyperref[results]{Results}\enspace\textcolor{slate!60}{/}\enspace
    \hyperref[example]{Example}\enspace\textcolor{slate!60}{/}\enspace
    \hyperref[verification]{Proof guide}\hspace{1.55em}
    \makebox[1.3em][r]{\color{ink}\bfseries\thepage}\strut}%
    \vskip3.4pt{\color{slate!45}\hrule height.4pt}}}
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty
  \let\@evenfoot\@empty}
\makeatother
\newtheoremstyle{statement}{7pt plus2pt}{7pt plus2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{statement}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\HH}{\mathsf H}
\newcommand{\EE}{\mathbb E}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}

\newcommand{\ha}{\dim_{\rm H}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lean}[1]{\texttt{#1}}

\begin{document}
\thispagestyle{empty}
\pdfbookmark[1]{Results}{start}
\phantomsection\label{results}
\noindent{\sffamily\small\color{sea}\bfseries GEOMETRY AND FRACTALS\hfill
\textcolor{slate}{Preprint 345\enspace/\enspace 27 December 2026}}
\par\vspace{5pt}{\color{sea}\hrule height .9pt}\vspace{12pt}
\noindent{\color{ink}\fontsize{22}{25.5}\selectfont\bfseries
An isolated minimum and effective\\
dimension bounds for projections of\\
the ternary Cantor product\par}
\vspace{7pt}
\noindent{\sffamily\small\color{slate}Sponsored by Axel Hu\hfill
\hyperref[verification]{Lean proofs and computational checks}}
\par\vspace{12pt}
\noindent\textbf{Abstract.}
We determine the three smallest Hausdorff dimensions of line
projections of the product of two uniform middle-thirds Cantor
measures. The third is the dimension of the sum with coefficients
$(1,2)$. It is below $0.969676$, while every larger value exceeds
$0.9718$. The gap follows by conditioning on all but at most five pairs of digits.
For integer coefficients of size $S=|p|+|q|>0$ we obtain a dimension
deficit of order at least $S^{-9}$ and a sufficient word length of
order $S^9\ln(2S+1)$ to detect it by full block entropy. Successive
entropy differences give nested intervals for the dimension. For
$(1,2)$ the first collision, increment certificate and change of
minimizer occur at lengths $2$, $3$ and~$12$.

\section{What a direction can cost}
\label{sec:main}
Let $A_j,B_j$, $j\ge1$, be mutually independent fair bits. Write
\[
 X=\sum_{j\ge1}3^{-j}A_j,\qquad Y=\sum_{j\ge1}3^{-j}B_j,\qquad
 D(p,q)=\ha\operatorname{law}(pX+qY).
\]
The usual Cantor variables are $2X,2Y$. A common nonzero scaling leaves
the dimension unchanged. A nonzero real pair $(p,q)$ specifies the
kernel $V=\{(x,y):px+qy=0\}$ and projection onto $V^\perp$. A direction
is rational if it has a nonzero integer representative. Entropy is
in bits, $\chi=\log_2 3$, and $\ln$ is the natural logarithm.

\begin{thm}[Isolated values]\label{main}
All these measures are exact dimensional. Write $t=|q/p|$ when
$p\ne0$. With $k$ ranging over $\ZZ$, the alternatives are
\begin{align*}
 pq=0 &\quad\Longrightarrow\quad D=1/\chi,\\
 t=3^k &\quad\Longrightarrow\quad D=3/(2\chi),\\
 t=2\cdot3^k\ \text{or}\ t=3^k/2 &\quad\Longrightarrow\quad D=D(1,2),\\
 \text{all remaining directions} &\quad\Longrightarrow\quad D>0.9718 .
\end{align*}
Moreover $D<1$ holds exactly in the rational directions.
\end{thm}

\noindent
The three values are approximately $0.630930$, $0.946395$ and
$0.969675$. Section~\ref{sec:gap} isolates the second using just one
bit. Sections~\ref{example} and~\ref{sec:third} isolate the third using the
increment bounds of \S\ref{sec:intervals}. For the deficit and the
known qualitative dichotomy see \S\S\ref{sec:power} and~\ref{sec:known}.
\clearpage

\section{Block entropy and the first overlap}
\label{sec:input}

For $n\ge0$ take the independent pairs in the order convenient for
reading low digits first, and set
\[
 U_n=\sum_{j=0}^{n-1}3^j A_{j+1},\qquad
 W_n=\sum_{j=0}^{n-1}3^j B_{j+1},\qquad
 S_n=pU_n+q W_n,\qquad H_n=\HH(S_n).
\]
Reversing the $n$ input pairs does not change their joint law. At length
$n$, the composition of the similarities
$(x,y)\mapsto((x+a)/3,(y+b)/3)$ has linear part $3^{-n}I$.
After projection its translation is encoded exactly by $S_n$ up to a
fixed scaling and reversal. Two words give the same projected map
precisely when their labels agree.

\paragraph{The input on dimension.}
We use the stationary similarity formula \cite[Theorem 1.3.1]{EO}.
The alphabet has four positive weights, the independent splice of the
past and future has the original law, and the fixed points affinely
span the plane. The rotations are trivial. The only subspaces containing
the line $V$ are $V$ and $\RR^2$. Their respective finite scores are
$H_n/(n\chi)$ and $1$, for $n\ge1$. Thus the formula gives exact
dimensionality and
\begin{equation}\label{eq:input}
 D(p,q)=\min\left\{1,\lim_{n\to\infty}\frac{H_n}{n\chi}\right\}.
\end{equation}
The entropy rate exists by subadditivity, since the label of a
concatenation is the sum of the first label and a scaled independent
second label. For rational directions Appendix~\ref{app:grid} proves
\eqref{eq:input} directly. In an irrational direction all labels are
distinct, so $H_n=2n$ and the general formula gives $D=1$.

\begin{prop}[First overlap]\label{first}
Two distinct words of length $n$ have equal labels if and only if $V$
has a nonzero integer normal $(u,v)$ with
$\max(|u|,|v|)\le (3^n-1)/2$. For a primitive integer normal one may
test the given pair itself.
\end{prop}

\begin{proof}
The differences of two $n$-digit strings with digits $0,1$ are exactly
the integers of absolute value at most $(3^n-1)/2$. Indeed, the digits
of a difference can be chosen independently from $-1,0,1$. Choosing
the least digit by reduction modulo three and dividing the remainder
by three gives the converse by induction.
A collision supplies a nonzero displacement $(a,b)\in V$ in this
square, hence the normal $(-b,a)$. Conversely $(v,-u)$ is realized by a
pair of words. All integer normals are multiples of a primitive one.
\end{proof}

\paragraph{Which finite tables determine the dimension?}
Keep the equivalence relations on the labelled words through level $n$.
A collision identifies $V$, since the displacement spans it. Before
the first collision all tables are discrete. They then agree both with
an irrational direction and with the normal $(1,3^n)$. The latter has
dimension $3/(2\chi)$ by the next section. Both examples have a unique
limiting minimizer. Thus even within that class a finite prefix
determines the dimension exactly when a collision has occurred.
\clearpage

\section{The bit that survives a delay}\label{sec:gap}

A coordinate projection reads one row of bits, so $H_n=n$. Suppose
next that $|q/p|$ is a power of three. Exchanging rows, rescaling both
coefficients, or replacing one row by its bitwise complement preserves
the entropy. We may take $(p,q)=(1,3^N)$ with $N\ge0$. At positions
where both rows contribute, the output is the sum of two fair bits,
of entropy $3/2$. There is no carry. Since these pairs and the remaining
single bits are independent,
\begin{equation}\label{eq:aligned}
 H_n=\tfrac32n+\tfrac12\min(n,N).
\end{equation}
This gives the first two cases of Theorem~\ref{main}.

For the remaining rational directions take $p=3^a u$, $q=3^b v$,
with $a,b\ge0$ and $3\nmid uv$. Complement one row, if necessary, so that
$u\equiv v\pmod3$. Since $u\ne v$, write
\[
 u-v=3^d t,\qquad d\ge1,\qquad 3\nmid t.
\]
For integer coefficients put $R_k=S_k\bmod 3^k$ and $G_k=\HH(R_k)$.
The residue of $S_n$ modulo $3^k$ is $R_k$ whenever $k\le n$.

\begin{lem}\label{gain}
For every $k\ge \max(a,b)+d$ one has
\[
 G_{k+1}-G_k\ \ge\ g,\qquad g=\frac{17-3\chi}{8}.
\]
\end{lem}

\begin{proof}
At height $k$ in the sum the contributing bits are
$A=A_{k-a+1}$ and $B=B_{k-b+1}$. Write $A',B'$ for the corresponding
bits $d$ places earlier. Give away all other bits of the word of length
$k+1$, together with $C=A'+B'$. Call this information $\mathcal F$.
The only four unrevealed entries lie in distinct row-position pairs.
Their contribution is
\[
 3^k(uA+vB)+3^{k-d}(uA'+vB')
 =3^{k-d}v C+3^k(uA+vB+tA').
\]
Thus $\mathcal F$ determines $R_k$. Up to an $\mathcal F$-dependent
translation and multiplication by a unit, the next digit reads
$A+B+A'$ or $A+B+B'$ modulo three. Indeed $t/u$ modulo three equals
$1$ or $-1$, and $-A'=B'-C$.

If $C=0$ or $2$, the extra bit is fixed. If $C=1$, it is fair and
independent of $A,B$. These two cases have probability $1/2$ each. The
conditional laws, up to permutation, have masses $(1,2,1)/4$ and
$(2,3,3)/8$. Hence
\[
 \HH(R_{k+1}\mid R_k)\ \ge\ \HH(R_{k+1}\mid\mathcal F)
 =\tfrac12\cdot\tfrac32+\tfrac12\left(\tfrac{11}4-\tfrac34\chi\right)=g .
\]
\end{proof}

Summation gives $H_n\ge G_n\ge(n-\max(a,b)-d)g$. The delay can be
arbitrarily large, but the limiting bound $D\ge g/\chi$ is independent
of it. Here $3/2<g<\chi$, as follows from $2^{17}<3^{11}$ and $3^5<2^8$.
Section~\ref{sec:third} will sharpen the bound to the exact next value.
\clearpage

\section{Nested bounds from consecutive entropies}\label{sec:intervals}

Fix a nonzero integer pair throughout this section. Write $S=|p|+|q|$,
$\Delta H_n=H_n-H_{n-1}$ and $\Delta G_n=G_n-G_{n-1}$ for $n\ge1$.
Both entropies start at zero. The integer carry
$\lfloor S_n/3^n\rfloor$ belongs to $[-S,S]$, also for negative
coefficients. Knowing it and $R_n$ recovers $S_n$. Thus
\begin{equation}\label{eq:carry}
 0\le H_n-G_n\le\log_2(2S+1).
\end{equation}
In particular the two rates coincide and are at most $\chi$.

\begin{thm}\label{interval}
The increments $\Delta G_n$ increase weakly and $\Delta H_n$ decrease
weakly. For every $n\ge1$,
\[
 \frac{G_n}{n\chi}\le\frac{\Delta G_n}{\chi}
 \le D(p,q)\le\frac{\Delta H_n}{\chi}\le\frac{H_n}{n\chi}.
\]
Both intervals have width at most $\log_2(2S+1)/(n\chi)$. In fact
for $w_n=\Delta H_n-\Delta G_n$ we have
\[
 \sum_{n\ge1}w_n\le\log_2(2S+1),\qquad
 \lim_{n\to\infty}n w_n=0 .
\]
\end{thm}

\begin{proof}
Put $Z_j=pA_j+qB_j$. The residue increment is the conditional
entropy of $R_n$ given $R_{n-1}$. Revealing the least digit pair
$E=(A_1,B_1)$ gives
\[
 \Delta G_{n+1}
 =\HH(R_{n+1}\mid R_n)
 \ \ge\ \HH(R_{n+1}\mid R_n,E)=\Delta G_n.
\]
Indeed, subtract $Z_1$, divide by three and reduce modulo $3^n$
and $3^{n-1}$, respectively. Given $E$, these are invertible
relabellings that give the two residues of the remaining rows. The remaining rows are independent of $E$.

For full labels, $\HH(S_n\mid E)=H_{n-1}$, so
$\Delta H_n=I(E;S_n)$. The transition $S_n\mapsto S_n+3^n Z_{n+1}$
adds independent noise. Data processing gives
$I(E;S_{n+1})\le I(E;S_n)$.

The average of either sequence of increments has limit $\chi D$
by \eqref{eq:input} and \eqref{eq:carry}. Monotonicity places each
increment between its average to date and its limit. The series of
nonnegative differences telescopes and \eqref{eq:carry} bounds its
partial sums. Since $w_n$ decreases weakly, the tail from just
beyond the halfway point gives
\[
 0\le n w_n\le 2\sum_{j=\lfloor n/2\rfloor+1}^n w_j
 \ \longrightarrow\ 0 .\qedhere
\]
\end{proof}

\paragraph{Computability.}
For a given integer pair, count the multiplicities of the labels,
then collect them by residue. This gives both entropies from integers
and logarithms. The theorem supplies a length in advance for any
prescribed accuracy, and a stopping test using the observed interval.
One may enclose the logarithms by rational numbers as in
\S\ref{example}. The cost of forming a histogram can still grow
exponentially with the length. No time bound polynomial in the bit
length of the normal is implied.
\clearpage

\section{The first correct choice}\label{sec:choice}

There are two ways to account for the dimension of an image on a line.
Keeping only the kernel $V$ charges the full label entropy. Enlarging
it to the plane discards the labels and charges one dimension for the
extra direction. Thus the comparison at length $n$ in \S\ref{sec:input}
is between the two scores
\[
 V\ \longmapsto\ \frac{H_n}{n\chi},
 \qquad\qquad
 \RR^2\ \longmapsto\ 1 .
\]
For integer directions the line eventually wins, even if the plane has
the smaller score for many lengths.

\begin{thm}[Exact switch]\label{switch}
Let $p,q$ be integers, not both zero. For $n\ge1$ let $M=4^n$ and let
$c_x$ count the words with label $x$. There exists a first length $N\ge1$
such that the unique finite minimizer is the plane for $1\le n<N$ and
the line for $n\ge N$. The following conditions are equivalent.
\begin{equation}\label{eq:inttest}
 n\ge N \qquad\Longleftrightarrow\qquad H_n<n\chi
 \qquad\Longleftrightarrow\qquad
 M^M < 3^{nM}\prod_{x:c_x>0}c_x^{c_x}.
\end{equation}
\end{thm}

\begin{proof}
The expression for $H_n$ is
$\log_2 M-M^{-1}\sum_x c_x\log_2 c_x$, with zero terms omitted.
Exponentiation gives the stated test. The left integer is a power of
two and the right one is divisible by three, so there is no tie.
By Theorem~\ref{interval}, $H_n/n$ decreases weakly. Its limit is
strictly below $\chi$ by Theorem~\ref{power} below. This proves the
assertion, including the possibility $N=1$.
\end{proof}

Once the line wins, the integer comparison will always succeed.
A certified upper bound on $N$ allows bisection in $n$. It is also
possible to double $n$ until \eqref{eq:inttest} succeeds and then bisect.
The number of comparisons and the work to perform each comparison are
different quantities.

\paragraph{A delay at fixed dimension.}
For $(p,q)=(1,3^a)$, $a\ge1$, the first overlap occurs at $a+1$ by
Proposition~\ref{first}. By \eqref{eq:aligned} the first correct
choice is instead
\[
 N=\left\lfloor\frac{a}{2\chi-3}\right\rfloor+1.
\]
Since $1/6<2\chi-3<1/5$, the first $5a$ choices are all wrong, yet
every choice from $6a$ onwards is correct. This is the example from
\cite{Second}. Theorem~\ref{switch} shows that the absence of
subsequent reversals holds for every rational direction.

\paragraph{A lower and an upper test.}
When there is no collision, $H_n=2n>n\chi$, so the first correct
choice cannot precede the first overlap. In the opposite direction
$\Delta H_n<\chi$ already proves $D<1$ without ensuring that
$H_n<n\chi$. The distinction is visible for two small coefficients in
\S\ref{example}.
\clearpage

\section{A polynomial gap below full dimension}\label{sec:power}

For an integer pair $(p,q)\ne(0,0)$ keep $S=|p|+|q|$. The key is
to find one frequency of the residue distribution that detects a
bias at \emph{every} depth. Measuring the bias of only the last digit
avoids dividing the entropy deficit by an additional block length.

\begin{thm}\label{power}
For any integer $r\ge1$ with $27^r\ge16S$, put $T_r=2^{41r+7}$. Then
\begin{equation}\label{eq:power}
 D(p,q)\le 1-\frac{1}{T_r\ln3},\qquad
 n>T_r\ln(2S+1)\quad\Longrightarrow\quad H_n<n\chi .
\end{equation}
One may replace $T_r$ in both bounds by $128(432S)^9$.
\end{thm}

For $e(t)=\exp(2\pi i t)$ and $k\in\ZZ$, write
\[
 F_n(k)=\EE\,e(kS_n/3^n),\qquad
 b_j(z)=\left|\frac{1+e(z/3^j)}{2}\right|.
\]
Reversing the order of the factors shows that
\begin{equation}\label{eq:product}
 |F_n(k)|=\prod_{j=1}^{n} b_j(kp)b_j(kq).
\end{equation}

\begin{lem}[One digit]\label{one}
If $3\nmid k$ then
$\Delta G_n\le\chi-|F_n(k)|^2/(4\ln2)$ for every $n\ge1$.
\end{lem}
\begin{proof}
Represent $R_n$ by the pair of its low residue $R_{n-1}$ and its most
significant ternary digit. Let $P$ denote this joint law. Let $Q$ keep
the same low residue and replace the last digit by an independent
uniform digit. Then $P\ll Q$ and
\[
 \sum_z P(z)\ln\frac{P(z)}{Q(z)}
   =(\chi-\Delta G_n)\ln2,\qquad
 |F_n(k)|\le\sum_z|P(z)-Q(z)|.
\]
The second inequality holds because the character has mean zero under
$Q$ by summing over the three possible top digits.

For completeness, for $x\ge0$, $y>0$ and real $s$ one has
\[
 x\ln(x/y)\ \ge\ x-y+s|x-y|-\tfrac12(x+y)s^2.
\]
For $x>0$ apply $a\ln(a/b)\ge a-b$ to $(x,m)$ and $(m,y)$,
where $m=(x+y)/2$. Multiplying the second inequality by $x/m$ and
adding yields the improvement $(x-y)^2/(4m)$ over $x-y$. Complete a
square. The zero case follows by continuity. Sum over the support of
$Q$, taking $s=|F_n(k)|/2$, to get the claim.
\end{proof}
\clearpage

\subsection{A common frequency by doubling}\label{freq}

Let $L$ be the least integer with $2^L>3^{2r}$. The candidate
frequencies are $2^i$, $0\le i<L$. All are at most $3^{2r}$ and
none is divisible by three. We work up to depth $5r$.
The first $3r$ levels account for the size of $p,q$, and the next
$2r$ accommodate the largest candidate frequency. The remaining
factors together will cost at most a factor of two in modulus.

\begin{lem}[Two bounds for the same chord]\label{chord}
For $c=p$ or $q$ and $j\ge1$,
\[
 \prod_{i=0}^{L-1} b_j(2^i c)
 \ \ge\ 2^{-L}\,3^{-\min(j,3r)}.
\]
\end{lem}

\begin{proof}
If $3^j\mid c$ every factor equals one. Otherwise, for
$z=e(c/3^j)$ the product is
$|1-z^{2^L}|/(2^L|1-z|)$.
The numerator is at least $4/3^j$. Indeed $z^{2^L}$ is a nontrivial
$3^j$-th root of unity. Take its argument divided by $2\pi$ in
$[-1/2,1/2]$ and use $|\sin(\pi t)|\ge2|t|$ there.
For the denominator we use both
\[
 |1-z|\le 2,\qquad
 |1-z|\le 2\pi|c|/3^j\le 8S/3^j.
\]
The first estimate suffices for $j\le3r$. For the rest, the second
and $16S\le3^{3r}$ give the stated bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{power}]
Use Lemma~\ref{chord} in \eqref{eq:product} at $n=5r$.
The cost in powers of three, counting both rows, is
$2\sum_{j=1}^{5r}\min(j,3r)=21r^2+3r$. Thus
\[
 \prod_{i=0}^{L-1}|F_{5r}(2^i)|^2
 \ \ge\ 2^{-20rL}3^{-2r(21r+3)}
 \ \ge\ 2^{-(41r+3)L}.
\]
The last inequality uses $3^{2r}<2^L$. Choose $k=2^i$ with $|F_{5r}(k)|^2\ge2^{-41r-3}$. Removing factors
preserves this bound at smaller depths. For $n=5r+a$ the extra factors
are the modulus of $\EE\,e(kS_a/3^{5r+a})$. The distance of each
phase from one is at most $8|k|S/3^{5r}\le1/2$. Therefore
$|F_n(k)|^2\ge2^{-41r-5}$ for \emph{all} $n\ge1$.

Lemma~\ref{one} gives $\Delta G_n\le\chi-1/(T_r\ln2)$.
Sum and use \eqref{eq:carry} to obtain
$H_n\le n\chi-n/(T_r\ln2)+\log_2(2S+1)$. This proves
\eqref{eq:power}. For the least admissible $r$,
$27^r\le432S$ and $2^{41}<27^9$, as required.
\end{proof}

This proves the rationality criterion in Theorem~\ref{main}.
The least admissible $r$ already gives the exponent
$41\ln2/\ln27<9$ in the height. The constants are large. We use
Theorem~\ref{interval} for actual dimension estimates.
\clearpage
\section{Three different lengths for the normal \texorpdfstring{$(1,2)$}{(1,2)}}\label{example}

The digit $A+2B$ is uniform on $\{0,1,2,3\}$. There is no collision
at length one. At length two the digit strings $03$ and $10$ already
agree, with the high digit written first. At length three the increment
bound certifies a strict dimension drop. The finite minimization
continues to choose the plane through length eleven.

\begin{center}
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}r r r r r@{}}
\toprule
$n$ & $G_n/(n\chi)$ & $\Delta G_n/\chi$ & $\Delta H_n/\chi$ & $H_n/(n\chi)$\\
\midrule
1 & 0.946394630357 & 0.946394630357 & 1.261859507143 & 1.261859507143\\
2 & 0.956060178348 & 0.965725726339 & 1.025260849554 & 1.143560178349\\
3 & 0.960365104278 & 0.968974956137 & 0.980609507143 & 1.089243287947\\
6 & 0.964993963568 & 0.969670484930 & 0.969771054059 & 1.029919270221\\
9 & 0.966554219668 & 0.969675068925 & 0.969676083481 & 1.009840765532\\
11 & 0.967121652597 & 0.969675103731 & 0.969675154013 & 1.002537942397\\
12 & 0.967334440293 & 0.969675104952 & 0.969675116302 & 0.999799373556\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The first two entropy columns round down, the last two up. In particular
\[
 \boxed{\quad 0.969675104952\ \le\ D(1,2)\ \le\ 0.969675116302 .\quad}
\]
The calculation also checks the opposite endpoint of the last column
at every $n\le11$, obtaining $H_n/(n\chi)>1$. Thus $N=12$.

\paragraph{Reproducing the bounds.}
Start with $c_0(0)=1$. For each $j$ and $a=0,1,2,3$, add $c_n(j)$
to $c_{n+1}(3j+a)$, initially zero. Grouping the counts by residue
modulo $3^{n+1}$ gives the second histogram. For either histogram
compute the entropy divided by $\chi$ from the natural logarithms
of its counts and of $2,3$. Strip off powers of two to reduce each
logarithm to an argument $1\le v\le2$. With $t=(v-1)/(v+1)$,
\[
 0\le\ln v-2\sum_{j=0}^{31}\frac{t^{2j+1}}{2j+1}
 \le\frac{2t^{65}}{65(1-t^2)}.
\]
Round these rational endpoints outwards to multiples of $10^{-30}$.
For a lower bound on a difference subtract an upper bound from a lower
one, and reverse the choices for an upper bound. All operations through
the last decimal rounding can thus be done with integers.
Appendix~\ref{app:two} gives an independent formal check and a
geometric bound on the width of the increment interval.

\paragraph{A comparison.}
Up to scaling, this is the uniform $(m,d)=(4,3)$ measure of
Hare, Hare, Morris and Shen \cite[Table~1, $d=3$, $r=m-d=1$]{HHMS}.
Their value
$0.9696751053$ lies in the interval above. Their calculation is more
precise. Our purpose here is to distinguish a collision, a certificate
of dimension drop and the point where the finite minimizer changes.
\clearpage
\section{The third dimension}\label{sec:third}

The short argument in \S\ref{sec:gap} keeps one hidden bit from the
first place where the coefficients disagree. Its bound
$g/\chi=0.965725\ldots$ still allows values below $D(1,2)$.
To see what obstructs a better bound, follow that bit to the next place
where its contribution can be seen. Two delays now matter. If they
coincide, we can use a carry from a neighbouring place.

\begin{lem}[Shifting the rows]\label{shifts}
For integers $p,q$ not both zero and $a,b\ge0$ integral,
\[
 D(3^a p,3^b q)=D(p,q).
\]
\end{lem}

\begin{proof}
Write $H_m(p,q)$ for the full label entropy at length $m$. For
$u,v\ge0$ integral put $L=a+b+u+v$. Then
\[
 H_m(3^u p,3^v q)\le H_{m+L}(3^a p,3^b q).
\]
In the longer word, number positions from zero. Keep positions $b+u+j$
of the first row and $a+v+j$ of the second, $0\le j<m$. Reveal every
other bit. Up to a known translation, the remaining sum is $3^{a+b}$
times the shorter label. The kept bits still have their original law.
The inequality follows by conditioning. Divide by $m\chi$ and pass to
the limit. Take $(u,v)=(0,0)$ and interchange the two pairs of shifts.
\end{proof}

It follows that all the ratios $2\cdot3^j,3^j/2$ in absolute value
give $D(1,2)$, by exchange, complementation and common scaling.
Irrational directions have full dimension. For the remaining rational
directions off the axes, remove powers of three from both coefficients
and choose signs so that $q\equiv p\not\equiv0\pmod3$. We may exclude
\[
 q=p,\qquad q=-2p,\qquad p=-2q.
\]
Indeed, these account for the powers of three and the ratios just
handled. Write $q-p=3^d t$ with $d\ge1$ and $3\nmid t$.
Exchanging the rows replaces $t$ by $-t$ without changing the
common residue. We can thus arrange $t\equiv-p\pmod3$. Put
\begin{equation}\label{eq:normal}
 P=3^d,\qquad r=p+t,\qquad q=(1-P)p+Pr,\qquad 3\mid r.
\end{equation}
If $r\ne0$, write $r=3^e u$, with $e\ge1$ and $3\nmid u$. If
$r=0$, set $e=d$ and $u=0$. In both cases let $s\in\{-1,0,1\}$
satisfy $u\equiv sp\pmod3$. We will use just the sign $s$, the
distinction between $d=e$ and $d\ne e$, and in the first case
whether $d=1$.
\clearpage

\subsection{Three choices of positions}\label{sec:windows}

Choose $m$ distinct positions $j_0,\dots,j_{m-1}$ in $[0,k]$.
Write $x_i,y_i$ for the bits at position $j_i$, $c_i=x_i+y_i$ and
$J=\sum_i 3^{j_i}(p x_i+q y_i)$. We seek two functions $h,z$ of these
bits and an integer-valued function $L$ such that
\begin{equation}\label{eq:observe}
 J\equiv L(h)+3^k pz \pmod {3^{k+1}}.
\end{equation}
Reveal $h$ and all unselected bits of the two rows of length $k+1$.
This determines $R_k$. Under this conditioning, $R_{k+1}$ reads
$z\bmod3$ up to an invertible relabelling since $3\nmid p$. The
unselected bits are independent of the selected ones. Thus Theorem~\ref{interval} gives
\begin{equation}\label{eq:local}
 \chi D(p,q)\ \ge\ \Delta G_{k+1}\ \ge\ \HH(z\bmod3\mid h).
\end{equation}
Below, $[a]_b$ is the remainder in $\{0,\ldots,b-1\}$, also for negative $a$.

\paragraph{Distinct delays.}
If $d\ne e$, take $k=d+e$ and positions $(0,d,e,k)$, in that order.
With $E=3^e$, use
\begin{align*}
 h&=(c_0,x_1-y_0,y_1,c_2),\qquad z=c_3-y_2+s y_0,\\
 L(h)&=p c_0+P\big(p(x_1-y_0)+q y_1\big)+Ep c_2 .
\end{align*}
Indeed the term at zero is $pc_0-Pp y_0+PEu y_0$. At position $e$
the correction to $Ep c_2$ is $-PEp y_2$ modulo $3PE$.
Keeping $y_1$ in $h$ leaves the term $Pq y_1$ intact, so the argument
works in either order of the two delays.

\paragraph{Coincident delays of one.}
Here $q=-2p+9u$ with $u\ne0$ by the exclusion $q\ne-2p$.
Use $(0,1,2)$ with $k=2$. Put $B=x_0-2y_0+3(x_1-2y_1)$. Then
$J\equiv pB+9p(c_2+s y_0)\pmod {27}$, so take
\[
 h=[B]_9,\qquad L(h)=ph,\qquad z=c_2+s y_0+\lfloor B/9\rfloor.
\]

\paragraph{Coincident delays of at least two.}
Here $q=(1-P)p+P^2u$. Take $k=2d$ and positions
$(0,d,2d,d-1,2d-1)$. Put $A=c_4-y_3$. Then use
\begin{align*}
 h&=(c_0,c_1-y_0,c_3,[A]_3),\\
 z&=c_2-y_1+s y_0+\lfloor A/3\rfloor,\\
 L(h)&=p\big(c_0+P(c_1-y_0)+(P/3)c_3+(P^2/3)[A]_3\big).
\end{align*}
The two extra positions contribute $p(Pc_3+P^2 A)/3$ modulo $3P^2$,
since $3d-1\ge2d+1$. Splitting $A$ into its remainder and carry gives
\eqref{eq:observe}. In $h$ the entry $c_1-y_0$ is kept in full.
For example, $A=-1$ gives $[A]_3=2$ but contributes $-1$ to $z$.
The five positions remain distinct even for $d=2$.
\clearpage

\subsection{Seven finite conditional entropies}\label{sec:tables}

The parameters $p,q,d,e$ no longer occur in the right side of
\eqref{eq:local}. There are two signs when $m=3$ or $4$, and three
when $m=5$. The next calculation treats all seven cases.

\begin{lem}\label{lem:seven}
For each observation above,
$\HH(z\bmod3\mid h)>(4859/5000)\chi$.
\end{lem}

\begin{proof}
For $N=4^m$ equiprobable inputs $w$ and an observation $f$, put
\[
 M(f)=\prod_w \#\{v:f(v)=f(w)\}.
\]
Thus $\HH(f)=\log_2 N-N^{-1}\log_2 M(f)$. For
$C=M(h)$ and $F=M(h,[z]_3)$, the conditional entropy in bits is
$N^{-1}\log_2(C/F)$. The table lists the exponents of $2,3,5,7$
in $C/F$. The last column displays the conditional entropy divided
by $\chi$, rounded to the nearest millionth.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}c c r r r r r r@{}}
\toprule
$m$ & $s$ & $N$ & $2$ & $3$ & $5$ & $7$ & Approx. $\HH/\chi$\\
\midrule
3 & $+1$ & 64 & 122 & 0 & $-10$ & 0 & 0.973808\\
3 & $-1$ & 64 & 90 & 6 & 0 & 0 & 0.980995\\
4 & $\pm1$ & 256 & 612 & $-108$ & $-20$ & 0 & 0.971990\\
5 & $0,+1$ & 1024 & 1912 & 48 & $-160$ & $-14$ & 0.971821\\
5 & $-1$ & 1024 & 1368 & 168 & $-20$ & 0 & 0.978332\\
\bottomrule
\end{tabular}
\end{center}

\noindent
For clarity, the following loop reproduces every row. Start the two
count arrays at zero and run over the $2^m$ binary strings $x$ and,
independently, the $2^m$ binary strings $y$. For each pair evaluate
$(h,z)$ by \S\ref{sec:windows} and add one to entries $h$ of the first
array and $(h,[z]_3)$ of the second. Multiply $b^b$ over the nonzero
counts $b$ in each array to get $C$ and $F$ respectively. With the
displayed factorizations the exact comparison in every row is
\[
 C^{5000}>F^{5000}\,3^{4859N}.
\]
This avoids using rounded logarithms in the inequality.
\end{proof}

\paragraph{An example.}
For $(1,8)$ change the sign of the second row. Then $-8=1-3^2$,
so $d=e=2$, $r=s=0$. Use the five positions $(0,2,4,1,3)$. The
fourth row of the table gives $\Delta G_5/\chi>0.9718$ for $(1,-8)$,
hence $D(1,8)>0.9718$.

\paragraph{Conclusion.}
By \eqref{eq:local} every direction left after the exclusions has
$D>0.9718$. Section~\ref{example} places $D(1,2)$ strictly between
$3/(2\chi)$ and $0.9718$. Together with Lemma~\ref{shifts}, this
proves the classification in Theorem~\ref{main}. The number $0.9718$
is a strict lower bound for the rest of the spectrum. We do not identify
the next value or assume it exists.
\clearpage
\section{Qualitative drop, size of the gap and density}\label{sec:known}

The distinction between rational and irrational directions already
follows from general results. We give the deductions to separate the
qualitative statement from the isolation and finite estimates.

\paragraph{Irrational directions.}
Normalize to $(1,t)$ with $t$ irrational. The four projected maps
have contraction $1/3$ and similarity dimension $2/\chi>1$ for the
uniform weights. If $D<1$, Hochman's theorem
\cite[Theorem~1.1]{Hoch} gives superexponentially close distinct
words at \emph{all} sufficiently large lengths. In particular there
would be nonzero integer pairs $(a_n,b_n)$ with
\[
 \max(|a_n|,|b_n|)<3^n,\qquad
 |a_n+t b_n|<3^{-2n}
\]
for all such $n$. Here we have multiplied the translation difference
by $3^n$. Consecutive pairs satisfy
\[
 |a_nb_{n+1}-a_{n+1}b_n|
 < 3^{-2n}3^{n+1}+3^{-2n-2}3^n <1
\]
eventually. Thus all sufficiently late pairs are integer multiples of
a single primitive vector. This contradicts irrationality, since the
nonzero absolute value of the linear form on that vector bounds all
those values from below.

\paragraph{Rational directions.}
At contraction $1/3$ the Mahler measure is $3$, and the finite
residue groups are $\ZZ/3^n\ZZ$. Maximal Garsia entropy would imply
complete vanishing at some finite level by Streck
\cite[Theorem~1.3]{Streck}. But the digit symbol
\[
 P(z)=\tfrac14(1+z^p)(1+z^q)
\]
never vanishes at an odd-order root of unity. Hence no product of the
digit factors can vanish at a primitive ternary frequency. This
excludes maximal entropy, giving $D<1$ by \eqref{eq:input}.
See also \cite[Propositions~5.1 and~5.2]{Streck} for residue
superadditivity, the limiting rate and the test for uniformity of the
new digit. In \S\ref{sec:power} a lower bound on one coefficient
works simultaneously at every depth. This is what makes the
deficit and the recovery length explicit in $|p|+|q|$.

\paragraph{Full dimension and absolute continuity.}
For algebraic irrational $t$, Jiang and Xi
\cite[Theorem~1.2]{JX} give an $L^2$ density in the present example.
The four digits are noncollinear and the sum of the squared weights
is $1/4<1/3$. Their Proposition~3.5 gives a
non-Liouville irrational direction with a singular projection.
Our conclusions concern dimension and finite entropy. They make no
density assertion for general irrational slopes.
\clearpage
\appendix
\section{A proof by finite convolution}\label{app:finite}

Here is a second route to a polynomial estimate in the height. It uses
only distributions on finite cyclic groups. For integers $p,q$,
not both zero, write $S=|p|+|q|$. Choose $m\ge1$ satisfying
$2^{m+1}S+1<3^m$. Put
\[
 B=3^m,\qquad L=2^m,\qquad A=1+2BL .
\]
Consider the $m$ digits above the first $k$ in $R_{k+m}$. Their law $P$
on $\ZZ/B\ZZ$ is the law of $S'_m+C$ modulo $B$, with $S'_m$ an
independent copy of $S_m$ and $C=\lfloor S_k/3^k\rfloor$. For a
probability mass function $f$ set $d(f)=\max_x|Bf(x)-1|$.

\begin{lem}\label{stacked}
For every $k\ge0$ one has $d(P)\ge A^{-2}$.
\end{lem}

\begin{proof}
Convolution satisfies $d(f*g)\le d(f)d(g)$. Indeed $B(f*g)(x)-1$ is
the average over $y$ of $(Bf(y)-1)(Bg(x-y)-1)$. Add $m$ independent
copies of a variable of law $P$, multiplying copy $i$ by $2^i$ for
$0\le i<m$. The multipliers are units, so the resulting discrepancy
is at most $d(P)^m$.

Group the new variables by input position. Each of the $2m$ bit
positions with coefficient $r=p3^j$ or $q3^j$, $0\le j<m$, now
contributes $r$ times an independent uniform variable on
$\{0,\ldots,L-1\}$. To remove such a convolution write
\[
 g(x)=L^{-1}\sum_{j=0}^{L-1}f(x-jr),\qquad
 f(x)-f(x-Lr)=L\big(g(x)-g(x-r)\big).
\]
The right hand side has modulus at most $2Ld(g)/B$. Since $L$ is
coprime to $B$, the steps $Lr$ and $r$ generate the same subgroup,
even for a nonunit $r$. Any two points in the same coset are at most
$B$ steps apart. Comparing $f(x)$ to the average $g(x)$ gives
$d(f)\le A\,d(g)$.

Remove all $2m$ convolutions. What remains is the law of a sum
of weighted carries, supported on the image of
$[-(L-1)S,(L-1)S]$. It misses a residue, hence
$1\le A^{2m}d(P)^m$.
\end{proof}

At least one mass differs from $1/B$ by $1/(BA^2)$ or more. Apply the
entropy inequality in Lemma~\ref{one} with the uniform distribution as
reference. Bounding the conditional block entropy by its marginal gives
\[
 G_{k+m}-G_k\le m\chi-\frac{1}{4(BA^2)^2\ln2}.
\]
Since the increments increase, $m\Delta G_{k+1}\le G_{k+m}-G_k$.
Thus $\Delta G_{k+1}\le\chi-1/(T\ln2)$ with $T=4m(BA^2)^2$.
Summing as before gives \eqref{eq:power} with $T$ in place of $T_r$. For $h=2S+1$ take the least $m$
with $(3/2)^m>h$. Then $2LS+1<B$, $m\le3h$ by Bernoulli's inequality
and $BA^2\le9\cdot108^m\le9(3/2)^{12m}$. Hence
$T\le972h(3h/2)^{24}$.
\clearpage
\section{Two multiplicities and a geometric estimate}\label{app:two}

For $(p,q)=(1,2)$ let $c(j)$ count the words at integer label $j$.
For the residue version first add the counts of all labels in each
class modulo $3^n$, then extend that histogram periodically in $j$.
In either case the counts $c'$ at the next level satisfy
\[
 c'(3j)=c(j)+c(j-1),\qquad c'(3j+1)=c'(3j+2)=c(j).
\]
Sample a uniform word, let $J$ be its label, and record
$(x,y)=(c(J),c(J-1))$. By complementing all input bits, the same
pair law is obtained with $J+1$ in place of $J-1$. Appending a new
low digit $a$ replaces $J$ by $3J+a$. For $a=0,1,2,3$, respectively,
the pair law is therefore updated by the equally likely maps
\[
 (x,y)\longmapsto
 (x+y,y),\quad (x,x+y),\quad (x,x),\quad (x+y,x).
\]
In the last case the actual neighbour used is $c(J+1)$. This is a
recursion for distributions. The initial pair is $(1,0)$ on the line
and $(1,1)$ on the residue circle.

\begin{prop}\label{geom}
For every $n\ge1$ the increment bounds for $D(1,2)$ have width at
most $2^{-n}/\chi$.
\end{prop}
\begin{proof}
The entropy at depth $k$ is $2k-\EE\log_2 x$. Put $u=1+y/x$.
The next increment is $2-\tfrac12\EE\log_2 u$, as the new first
count is equally likely to be $x$ or $x+y$. The four maps act on $u$
as
\[
 2-1/u,\qquad 1+u,\qquad 2,\qquad 1+1/u .
\]
Couple the two chains by using the same choices. In the distance
$|\log_2 u-\log_2 v|$ the second and fourth images have distances
whose sum equals the input distance, since $(1+u)/(1+1/u)=u$ and
their monotonicities are opposite. The third distance vanishes. The
first is at most the input distance, since $2-1/u$ increases on
$[1,\infty)$ and $(2-1/u)/u$ decreases there. Thus the expected
distance contracts by a factor of at least two. It starts at one.
At depth $n-1$ the difference of the expected logarithms is therefore
at most $2^{1-n}$ in absolute value, as required.
\end{proof}

\paragraph{Certifying the table.}
Lean sums tests of the two counts over words. To bound $\log_2 x$
it maintains separate pairs $(e,v)$ for the lower and upper bounds,
both starting at $(0,2^{192}x)$. After $k$ steps the quantity $2^e v$
lies on the chosen side of $2^{192}x^{2^k}$. For an integer shift $b\ge0$,
replace $e$ by $2e+b$ and set $w=v^2/2^{192+b}$. Replace $v$ by
$\lfloor w\rfloor$ for the lower bound and $\lfloor w\rfloor+1$ for the upper.
After 62 steps, a lower significand at least $2^{192}$ gives a lower
bound $e/2^{62}$, and an upper one at most $2^{193}$ gives the upper
bound $(e+1)/2^{62}$. The check includes the necessary size tests.
At lengths one through twelve both $H_n/\chi$ and $G_n/\chi$ are
enclosed to width $10^{-16}$. Differencing consecutive enclosures
gives each normalized increment to width $2\cdot10^{-16}$.
\clearpage
\section{A direct dimension argument at rational slopes}\label{app:grid}

Write a rational direction in integer coordinates $(p,q)$ and set
$S=|p|+|q|$. Tripling modulo one removes the first projected digit.
This gives a direct proof of \eqref{eq:input} for these directions.

Write $Z=pX+qY$, let $\mu$ be its law on $\RR$ and $\nu$ the law of
its fractional part. The map from the digit sequence to $\{Z\}$ sends
the shift to $T(y)=3y\bmod 1$ since $pA_1+qB_1$ is integral.
Thus $\nu$ is invariant and ergodic. Denote the half-open triadic intervals of length $3^{-n}$
on the circle by $\mathcal P_n$. Reversing the first $n$ digit pairs,
we find that the label of the cell containing $\{Z\}$ has the law
\[
 \lfloor 3^n\{Z\}\rfloor
 \ \stackrel{\rm law}{=}\ (S_n+\lfloor Z'\rfloor)\bmod 3^n,
\]
where $Z'$ is an independent copy of $Z$. Each of this label and $R_n$
recovers the other given the terminal carry in this coupling. Hence
$|\HH_\nu(\mathcal P_n)-G_n|\le\log_2(2S+1)$.
By the Shannon--McMillan--Breiman theorem for $\mathcal P_1$,
for $\nu$-almost every $y$ we have
\[
 -\frac{\log_2\nu(\mathcal P_n(y))}{n}
 \ \longrightarrow\ h:=\lim_{n\to\infty}G_n/n .
\]
Here $\mathcal P_n$ is the join of the first $n$ inverse images
starting with the identity. The limit of its normalized entropy exists
by subadditivity. The terminal carry bound above and \eqref{eq:carry}
then transfer the limit to $G_n/n$ and $H_n/n$.

\paragraph{Lifting to the line.}
Use the same half-open grid on $\RR$, writing $J_n(z)$ for the cell
of $z$. Its projection is $I=\mathcal P_n(\{z\})$. We have
$\mu(J_n(z))\le\nu(I)$. For each $I$ at most $2S+1$ lifted cells
can meet the support of $\mu$. For fixed $\varepsilon>0$ the total
mass of cells with $\mu(J)<2^{-\varepsilon n}\nu(I)$ is therefore
at most $(2S+1)2^{-\varepsilon n}$. By Borel--Cantelli, taking
$\varepsilon$ through a sequence decreasing to zero, the grid
information on the line has the same limit $h$.

\paragraph{From cells to balls.}
The mass of cells $J$ having an immediate neighbour of mass greater
than $2^{\varepsilon n}\mu(J)$ is at most $2\cdot2^{-\varepsilon n}$,
by summing the two shifted lists of masses. Apply Borel--Cantelli
again. A ball of radius $3^{-n}$ centred at $z$ contains $J_n(z)$
and meets at most its two immediate neighbours in addition. The
logarithmic information per digit therefore still tends to $h$.
Squeezing between consecutive radii gives local dimension $h/\chi$
almost everywhere, hence exact dimensionality and
$\ha\mu=h/\chi$. This is \eqref{eq:input}, since $h\le\chi$.

\paragraph{A second proof by blocks.}
Fix a reference sequence and put $C=2S+1$. Matching its first $m$
consecutive $k$-digit block labels puts a sample in the ball of radius
$C3^{-mk}$. Conversely, inside this ball the difference $d_i$ of the
integer prefixes at position $ik$ satisfies $|d_i|\le2C$ for $i\le m$
since $|Z|\le S$. The block labels differ by $d_{i+1}-3^k d_i$.
Allow a separate choice of the two carries for each block.
Each sample label can then match at most $N=(4C+1)^2$ reference
labels. For a random reference label let $a,b$ be its exact and
relaxed match probabilities. Summing over reference labels cancels
their masses $a$, giving $\EE(b/a)\le N$ and $\EE\log_2(b/a)\le\log_2 N$.
Conditional on the reference, both tests multiply over blocks.
As $\EE[-\log_2 a]=H_k$, the strong law bounds the lower and upper
local dimensions between $(H_k-\log_2 N)/(k\chi)$ and $H_k/(k\chi)$
almost surely for every $k$. Let $k\to\infty$.
See the \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/papers/ternary-projections/direct/README.md\#proof-by-independent-block-tests}{block proof} and \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/papers/ternary-projections/direct/BlockTests.lean\#L451}{\lean{Direct.direct\_input}}.
\clearpage
\linespread{1}\selectfont
\section{Guide to the proofs and checks}\label{verification}
\small

The \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/papers/ternary-projections/README.md}{proof guide} and \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/papers/ternary-projections/Audit.lean}{checklist} use
Lean 4.29.0 with Mathlib. For all real directions apply
\href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/formal/TernaryProjections/Recovery.lean\#L1350}{\lean{Scalar.classification}} and \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/formal/TernaryProjections.lean\#L737}{\lean{ThirdValue.scalar\_third}}
together. The former identifies the scalar law and transfers dimension
from the orthogonal image using the stationary similarity formula.
The latter classifies the third value. The root module below is
\lean{TernaryProjections}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll l@{}}
\toprule
Place & Module & Entry points\\
\midrule
\S\S\ref{sec:main}--\ref{sec:gap} & \lean{Isolation} & \lean{exact\_projection}, \lean{isolated\_minimum}\\
\S\ref{sec:input} & & \lean{height\_test}, \lean{finite\_decision}\\
\S\ref{sec:gap} & & \lean{small\_table}, \lean{residue\_gain}\\
\midrule
\S\S\ref{sec:main}, \ref{sec:intervals} & \lean{Carries} & \lean{strict\_test}, \lean{bracket}, \lean{step\_bracket}\\
\S\ref{sec:intervals} & & \lean{rises}, \lean{falls}, \lean{summable\_width}\\
\S\ref{sec:choice} & & \lean{no\_tie}, \lean{exact\_switch}\\
\midrule
\S\ref{sec:power} & \lean{Recovery} & \lean{pick\_frequency}, \lean{uniform\_loss}\\
& & \lean{ninth\_gap}, \lean{ninth\_recovery}\\
Appendix~\ref{app:finite} & & \lean{height\_gap}, \lean{polynomial\_recovery}\\
\midrule
\S\ref{example} & \lean{Example} & \lean{first\_collision}, \lean{first\_deficit}, \lean{first\_winner}\\
Appendix~\ref{app:two} & & \lean{geometric\_width}, \lean{dimension\_interval}\\
\midrule
\S\ref{sec:third} & Root & \lean{shifts}, \lean{window\_bound}, \lean{checks}, \lean{scalar\_third}\\
\bottomrule
\end{tabular}
\end{center}

\noindent
For integer coefficients \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/papers/ternary-projections/direct/GridLift.lean\#L329}{\lean{Triadic.grid\_input}}
(Appendix~\ref{app:grid}) and \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/papers/ternary-projections/direct/BlockTests.lean\#L451}{\lean{Direct.direct\_input}} each prove exact
dimensionality and both entropy limits. The \href{https://github.com/AxelHu/math-research/blob/cfd859a2120a639f04265f06352c979d73520202/papers/ternary-projections/direct/AuditRoutes.lean\#L64}{dependency check}
rules out the stationary formula and any use of one direct proof by
the other. The kernel checks the interval in \S\ref{example} and the seven
inequalities in \S\ref{sec:tables}. Separate scripts use series and integer
powers. The literature comparisons in \S\ref{sec:known} are on paper.

\paragraph{Credit.}
Axel Hu sponsored this work. AI systems carried out the research,
writing and formalization. No human authorship is claimed.

\end{document}